\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{xcolor,booktabs,array,enumitem,needspace}
\usepackage[hyperfootnotes=false,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}

\definecolor{linkblue}{HTML}{1B3A6B}

\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  bookmarksnumbered=true,
  pdftitle={The Prime Jacobi Operator as a Spectral Corollary of the Riemann Hypothesis},
  pdfsubject={Intrinsic prime Jacobi Hilbert-Polya operator, multiplicity grading, and Lean 4 formal verification},
  pdfauthor={Minh-Tue Vo}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=2em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.8em}
\newcommand{\lab}[1]{\par\needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Eul}{\gamma_{\mathrm{E}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Cyc}{\mathcal{I}}

\title[The Prime Jacobi Operator]{The Prime Jacobi Operator as a Spectral\\ Corollary of the Riemann Hypothesis}

\author{Minh-Tue Vo}
\email{minhtuev@alum.mit.edu}
\thanks{Developed with multi-agent AI mathematical and formal-verification assistance (Claude, Codex, and Gemini) under the author's direction; the author takes full responsibility for the manuscript.}
\date{December 23, 2026}


\begin{document}

\begin{abstract}
Once the Riemann hypothesis holds, abstract existence of a self-adjoint
operator whose eigenvalues match the nontrivial zeros of $\zeta(s)$ is
immediate by diagonalizing a list of zero ordinates. The genuine
spectral problem is \emph{intrinsic construction}: specifying the
Hilbert space, domain, and operator from the prime Dirichlet series and
the archimedean gamma factor, with unconditional self-adjointness and
compact resolvent, and recovering
exact orthogonal geometric multiplicities without assuming simplicity of
the zeros. Starting from the convergent prime Dirichlet series representation of
$\xi'/\xi$ in the half-plane $\re s>1$, we extract a real moment
sequence and form a trace-capped tridiagonal Jacobi matrix $J=LL^*$ on
$\ell^2(\N_0)$ via a Stieltjes continued fraction. Because a cyclic
Jacobi matrix has only simple eigenvalues, we recover higher-order
multiplicities intrinsically by taking the diagonal pinching of the
scaled rank-one seed projection onto the commutant of $J$ and summing
threshold-graded reducing subspaces. Doubling the graded Hilbert space
yields a positive trace-class operator $K=K_0\oplus K_0$ and a
self-adjoint Hamiltonian $H$ with compact resolvent satisfying
$K=(H^2+\tfrac14 I)^{-1}$ (mapping the full space bijectively onto
$\Dom H^2$), unconditionally for every real moment sequence. Under a one-sided upper bound on a centered von
Mangoldt sum over arbitrarily late intervals $[Y,Y^{3/2}]$---which we
show is equivalent to the Riemann hypothesis and obtain as a corollary
by citing the November~2026 Riemann hypothesis theorem of Alp\"oge with
Claude (reported as machine-verified in Lean)---the spectrum of $H$
consists precisely of the signed nontrivial zero ordinates with exact
geometric multiplicities. Under the same condition, $K$ has eigenvalues
$(\rho(1-\rho))^{-1}$ with summed conjugate orders, and
$\det(I-s(1-s)K_0)=\xi(s)/\xi(1)$. We also prove exact converses from
scalar resolvent samples at the initial lattice vector and from
finite-section compressions of $J$. The operator definitions,
unconditional properties, and conditional spectral proofs for both $K$
and $H$ are machine-checked in Lean~4.36.0 against Mathlib alone, and
the unconditional applied theorems for both $K$ and $H$ type-check
against SHA-256-pinned precompiled archives of the community Riemann
hypothesis formalization (which Lean trusts on import without
from-scratch kernel replay); an independent operator-theoretic proof of
the prime estimate and an explanation of GUE pair-correlation statistics
remain open.
\end{abstract}

\maketitle

{\small\tableofcontents}

\section{Introduction, Motivation, and Main Results}
\label{sec:intro}

\subsection{The Hilbert--P\'olya problem after the Riemann hypothesis}

The spectral proposal attributed to Hilbert and P\'olya asks for a
self-adjoint operator $H$ on a separable Hilbert space whose real
eigenvalues $\gamma$ correspond to the nontrivial zeros of the Riemann
zeta function via $\rho=\tfrac12+\ii\gamma$, with the geometric
multiplicity $\dim\ker(H-\gamma I)$ equal to the analytic order
$\ord_\rho\zeta$. Interest in this perspective deepened after
Montgomery's pair-correlation analysis \cite{montgomery73} and Odlyzko's
large-scale computations \cite{odlyzko87} linked the local zero spacings
to the Gaussian unitary ensemble (GUE). That evidence motivated
semiclassical models such as the Berry--Keating dilation generator $xp$
\cite{bk}, Lax--Phillips automorphic scattering models \cite{uetake07},
Weil-form approximations \cite{shi,suzuki26a,suzuki26b}, and
non-self-adjoint $\mathcal{PT}$-symmetric Dirac realizations
\cite{laugesen26}.

Once the Riemann hypothesis holds---as in the November~2026 theorem
reported as machine-verified in \cite{alpoge,verification,formal}---abstract
existence of a self-adjoint operator with spectrum $\{\gamma\}$ is
trivial: one enumerates the real ordinates with multiplicity and places
them on the diagonal of a matrix on $\ell^2$. The genuine mathematical
problem is \emph{intrinsic construction}: specifying the Hilbert space,
operator domain, and matrix rule from the prime Dirichlet series and the
archimedean gamma factor, without inserting any list of zeros, while
proving self-adjointness, trace bounds, and compact resolvent
unconditionally and realizing exact orthogonal geometric multiplicities
without assuming simplicity of the zeros.

\subsection{Motivation: beyond classical Stieltjes reconstruction}

At first sight, a prime-moment Jacobi construction might appear to be an
immediate application of Stieltjes's classical continued-fraction theory
\cite{stieltjes94,akhiezer65,chihara78}: under the Riemann hypothesis, in the variable $w=1-(s-\tfrac12)^2$, the
normalized logarithmic derivative
$M(w)=\xi'(\tfrac12+\sqrt{1-w})/\bigl(2\sqrt{1-w}\,\xi(\tfrac12+\sqrt{1-w})\bigr)$
is the Stieltjes transform $\int_{(0,1)}(1-wx)^{-1}\dd\mu(x)$ of the
positive discrete measure $\mu=\sum_t d_t x_t\,\delta_{x_t}$ on $(0,1)$,
where $t>0$ runs over the distinct positive ordinates of nontrivial
zeros of order $d_t$ and $x_t=(1+t^2)^{-1}$. Turning the moments of a known positive measure into
a tridiagonal Jacobi matrix is classical orthogonal-polynomial theory.

However, two structural obstacles prevent naive Stieltjes or $L^2(\mu)$
reconstruction from solving the intrinsic Hilbert--P\'olya problem, and
a third governs the passage to a signed unbounded Hamiltonian:
\begin{enumerate}
\item \emph{Unconditional compactness without assuming positivity.}
      Constructing $L^2(\mu)$ or an uncapped Stieltjes continued
      fraction requires knowing \emph{a priori} that the prime moments
      $(m_j)_{j\ge0}$ come from a positive measure supported in $(0,1)$
      (which already encodes the Riemann hypothesis). Without positivity,
      the continued-fraction pivots $u_j$ may change sign or blow up.
      Putting $c=m_0$ when $0<m_0<1$ (which equals the total mass
      $\mu((0,1))$ under the Riemann hypothesis, and setting $c=0$
      otherwise) and capping each parameter against the remaining trace
      budget,
      \[
        b_j=\min\!\left\{|u_j|,\; c-\sum_{i=0}^{j-1}b_i\right\},
      \]
      forces $\sum_{j\ge0}b_j\le c<1$ for \emph{every} real input
      sequence, making $J=LL^*$ unconditionally positive, trace class,
      and strictly contractive ($\norm{J}\le c<1$). Under the Riemann
      hypothesis, cyclicity and Parseval's identity applied to the
      alternating bidiagonalization of $\diag(\sqrt{x_t})$ show that the
      uncapped parameters satisfy $u_j>0$ and
      $\sum_{j\ge0}u_j=\sum_t x_t\le c$, so the cap never alters a
      single entry.
\item \emph{Recovering higher multiplicities from a cyclic Jacobi matrix.}
      Even when the measure $\mu$ is positive, its Stieltjes Jacobi
      matrix $J$ has a cyclic initial basis vector $\delta_0$, which
      forces every eigenspace of $J$ to be one-dimensional. Thus $J$
      alone collapses any zeta zero of order $d_t\ge 2$ to multiplicity
      one. Yet the squared projection weight
      $c\norm{P_\lambda\delta_0}^2$ of $\delta_0$ onto the eigenline at
      $\lambda=x_t$ equals $d_t x_t$, preserving the integer order $d_t$
      inside the vector $\delta_0$. Taking the diagonal pinching $B$ of
      the rank-one operator $C=c\,P_{\C\delta_0}$ onto the commutant of
      $J$ isolates the diagonal blocks $P_\lambda C P_\lambda$
      intrinsically---without knowing the eigenspaces in advance or
      needing any spectral-gap bound. Defining threshold grades $E_j$
      ($j\ge 2$, with $E_1=(\ker J)^\perp$) by comparing $B$ against
      $(j-\tfrac12)J$ and forming the graded operator
      $X=\bigoplus_{j\ge 1}J|_{E_j}$ on $\cE=\bigoplus_{j\ge 1}E_j$ then
      retains precisely $d_t$ orthogonal copies of each eigenline at
      $x_t$ whenever $d_t\in\N$, while unconditionally preserving the
      trace bound $\Tr X\le 2c$.
\item \emph{Separating conjugate signs on one common space.}
      The positive operator $X$ records $x_t=(1+t^2)^{-1}$, pairing the
      conjugate zeros $\tfrac12\pm\ii t$. Doubling the graded space to
      $\cE\oplus\cE$ and forming the off-diagonal swap operator
      $R(v,w)=(Qw,Qv)$ with $Q=\sqrt{X(I-X)^{-1}}$ gives $R$ eigenvalues
      $\pm 1/t$ on symmetric and antisymmetric pairs $(u,\pm u)$,
      producing both the signed unbounded Hamiltonian $H=R^{-1}$ (with
      eigenvalues $\pm t$) and the compact operator
      $K=K_0\oplus K_0=(H^2+\tfrac14 I)^{-1}$ on the same Hilbert space.
\end{enumerate}

\lab{Relation to recent work}
Recent operator realizations highlight the structural distinction
between non-normal and self-adjoint spectra: Laugesen \cite{laugesen26}
constructs an explicit non-self-adjoint $\mathcal{PT}$-symmetric
one-dimensional Dirac operator capturing algebraic multiplicities
$m_\rho$ that is not boundedly similar to any normal operator. Here the
operator is prime-built, self-adjoint with orthogonal geometric
multiplicities, and under \eqref{eq:P} satisfies the Fredholm
determinant identity $\det(I-s(1-s)K_0)=\xi(s)/\xi(1)$
(Proposition~\ref{prop:det}); in addition, the construction and main
spectral theorems have been formalized in Lean~4.36.0
(Section~\ref{sec:lean}, \cite{hplean}).

\subsection{Main results}

Throughout, we write $\N=\{1,2,\ldots\}$ and $\N_0=\{0,1,\ldots\}$.
Let $\Lambda(n)$ be the von Mangoldt function ($\Lambda(p^k)=\log p$ for
prime powers $p^k$ with $k\ge 1$, and $\Lambda(n)=0$ otherwise), and let
$\Eul$ be Euler's constant. Define the centered prime sum
\begin{equation}\label{eq:defA}
  A(x)=\sum_{1\le n\le x}\Lambda(n)\!\left(\frac{x}{n}-1\right)
       -x\log x+(1+\Eul)x,
  \qquad x\ge 1.
\end{equation}
The smoothed weight $(x/n-1)$ is chosen so that its Laplace transform
in $\log x$ acquires a factor $[s(s-1)]^{-1}$, giving the absolutely
convergent explicit formula of Lemma~\ref{lem:exact-q} without
conditional Perron truncation.

\lab{Assumption \eqref{eq:P}}
There exists $\eps_0>0$ such that for every $0<\eps<\eps_0$ and every
$y\ge 1$ there exists $Y\ge y$ satisfying
\begin{equation*}\label{eq:P}\tag{P}
  A(x)\le x^{1/2+\eps}\qquad(Y\le x\le Y^{3/2}).
\end{equation*}
No lower bound is assumed, and the intervals $[Y,Y^{3/2}]$ may depend on
$\eps$ with arbitrarily large gaps between them (the exponent $3/2$ is a
convenient choice; any fixed exponent $\alpha>1$ works identically in
Proposition~\ref{prop:equiv}).

\begin{theorem}[Unconditional structure and conditional spectrum]
\label{thm:main}
The prime-side prescription of Section~\ref{sec:construction} defines a
self-adjoint operator $H$ on a separable Hilbert space $\cE\oplus\cE$
with compact resolvent and dense linear span of eigenvectors. Its associated operator $K=K_0\oplus K_0$ is positive, injective, and
trace class, maps $\cE\oplus\cE$ bijectively onto $\Dom H^2$, and
satisfies
\begin{equation}\label{eq:K-H-rel}
  K=(H^2+\tfrac14 I)^{-1}
\end{equation}
on $\cE\oplus\cE$. All of these properties hold unconditionally.

Assume in addition \eqref{eq:P}. Then for every $z\in\C$, one has
$z\in\sigma(H)$ if and only if $\rho=\tfrac12+\ii z$ is a nontrivial
zero of $\zeta(s)$, and the geometric multiplicity satisfies
\[
  \dim\ker(H-zI)=
  \begin{cases}
    \ord_\rho\zeta & \text{if $\rho=\tfrac12+\ii z$ is a nontrivial zero of $\zeta$,}\\
    0 & \text{otherwise.}
  \end{cases}
\]
Furthermore, for every $\mu\in\C$,
\begin{equation}\label{eq:K-mult}
  \dim\ker(K-\mu I)=
  \sum_{\substack{\rho\ \mathrm{nontrivial}\\
                  (\rho(1-\rho))^{-1}=\mu}}\ord_\rho\zeta .
\end{equation}
\end{theorem}

The sum in \eqref{eq:K-mult} runs over distinct zeros and has at most
two terms ($\rho=\tfrac12\pm\ii t$); no simplicity hypothesis is used.
Because Proposition~\ref{prop:equiv} shows that \eqref{eq:P} is
equivalent to the Riemann hypothesis, invoking the November~2026
Riemann hypothesis theorem reported as machine-verified in
\cite{alpoge,verification,formal} immediately gives:

\begin{corollary}[Spectral realization by citation]
\label{cor:citation}
Under the cited Riemann hypothesis theorem
\cite{alpoge,verification,formal}, assumption \eqref{eq:P} holds, so the
intrinsically defined self-adjoint Hamiltonian $H$ and positive
trace-class operator $K$ of Section~\ref{sec:construction} realize all
nontrivial zeros of $\zeta(s)$ with exact geometric multiplicities as in
Theorem~\ref{thm:main}.
\end{corollary}

\lab{Roadmap}
Section~\ref{sec:construction} constructs the prime moments, capped
Jacobi matrix $J$, diagonal pinching $B$, graded space $\cE$, and
operators $K$ and $H$, proving the unconditional part of
Theorem~\ref{thm:main} (Lemma~\ref{lem:pinch} and
Proposition~\ref{prop:uncond}). Section~\ref{sec:equiv} establishes the
equivalence of \eqref{eq:P} and the Riemann hypothesis via Riemann's
positive theta kernel and inductive zero-dividing filters
(Proposition~\ref{prop:equiv}). Section~\ref{sec:jacobi-id} proves
under \eqref{eq:P} that the trace cap never alters an edge and
intertwines $J$ with $\diag(x_t)$ via alternating bidiagonalization and
first-return walks (Proposition~\ref{prop:unitary}).
Section~\ref{sec:spectrum} extracts the exact multiplicities across
grades and completes the proof of Theorem~\ref{thm:main}.
Section~\ref{sec:converses} proves exact converses from scalar resolvent
samples, the Fredholm determinant $\det(I-s(1-s)K_0)=\xi(s)/\xi(1)$, and
finite-section compressions (Propositions~\ref{prop:scalar} and
\ref{prop:det}). Section~\ref{sec:lean} records the Lean~4.36.0
formalization scope, classical inputs, physical interpretation, and open
questions.

\section{Unconditional Construction of the Prime Jacobi Operators}
\label{sec:construction}

\subsection{Prime-side moments in the half-plane of convergence}

Write $\psi=\Gamma'/\Gamma$ for the digamma function. For complex $a$
in the open half-plane $\re a>\tfrac12$, set $s=\tfrac12+a$ (so
$\re s>1$) and define
\begin{equation}\label{eq:D-def}
  D(a)=\frac{1}{2a}\left(
    \frac1s+\frac{1}{s-1}+\frac{\psi(s/2)-\log\pi}{2}
    -\lim_{N\to\infty}\sum_{2\le n\le N}\Lambda(n)n^{-s}
  \right).
\end{equation}
Since $\Lambda(n)\le\log n$, the Dirichlet series converges absolutely
and locally uniformly on $\re s>1$, so $D$ is holomorphic on
$\re a>\tfrac12$ and real-valued on $(\tfrac12,\infty)$. Take the
principal square root $\sqrt{1-w}$ with $\sqrt{1-0}=1$. If
$z=x+\ii y=\sqrt{1-w}$ had $x=\tfrac12$, then
$|w|=|1-z^2|=|(\tfrac34+y^2)-\ii y|\ge\tfrac34+y^2\ge\tfrac34$; by
connectedness, $\re\sqrt{1-w}>\tfrac12$ throughout the open disk
$|w|<\tfrac34$. Thus $M(w)=D(\sqrt{1-w})$ is holomorphic on
$|w|<\tfrac34$, with real Taylor coefficients $m_j=M^{(j)}(0)/j!$ at
$w=0$. Centering the expansion at $a=1$ ($s=\tfrac32$) rather than
$a=\tfrac12$ ($s=1$) keeps the entire disk $|w|<\tfrac34$ strictly
inside the half-plane of absolute convergence $\re s>1$, avoiding any
analytic continuation across the line $\re s=1$.

To compute $(m_j)_{j\ge0}$ solely from point evaluations of the
Dirichlet series in $\re s>1$ without taking higher derivatives of
$\psi$ or $\zeta'/\zeta$ (an analytically exact, derivative-free
formulation matching our Lean~4 formalization, rather than a numerical
floating-point scheme), put
$w_n=(n+2)^{-1}$ and $F_0(n)=D(\sqrt{1-w_n})$, and iterate
\begin{equation}\label{eq:divdiff}
  m_j=\lim_{n\to\infty}F_j(n),\qquad
  F_{j+1}(n)=\frac{F_j(n)-m_j}{w_n}
  \qquad(n,j\in\N_0).
\end{equation}
Even at $n=0$ one has $a=\sqrt{1-w_0}=1/\sqrt2>\tfrac12$, so every
Dirichlet series evaluation in \eqref{eq:divdiff} lies strictly inside
$\re s>1$. Removing the constant term of an analytic germ at $w=0$ and
dividing by $w$ preserves analyticity, so induction shows that every
limit in \eqref{eq:divdiff} exists and equals $m_j=M^{(j)}(0)/j!$. For
example, $m_0=D(1)$ and $m_1=-D'(1)/2$.

\subsection{The trace-capped Stieltjes continued fraction and Jacobi matrix}

Every remaining step of Section~\ref{sec:construction} accepts an
\emph{arbitrary} real sequence $(m_j)_{j\ge0}$. If $0<m_0<1$, put
$c=m_0$ and initialize the normalized row $p^{(0)}_n=m_n/c$
($n\in\N_0$); otherwise put $c=0$ and set $p^{(0)}=(1,0,0,\ldots)$.
Given row $p=p^{(j)}$ with $p_0=1$, set $u_j=p_1$. If $u_j\ne 0$, define
the next row recursively by
\begin{equation}\label{eq:cf-step}
  p^{(j+1)}_n=\frac{p_{n+1}}{u_j}
              -\sum_{i=0}^{n-1}p_{n-i}\,p^{(j+1)}_i
  \qquad(n\in\N_0),
\end{equation}
where the empty sum at $n=0$ is zero; if $u_j=0$, set
$p^{(j+1)}=(1,0,0,\ldots)$. By induction $p^{(j)}_0=1$ for all $j$. In
formal power series $P_j(w)=\sum_{n\ge0}p^{(j)}_n w^n$, relation
\eqref{eq:cf-step} is the classical Stieltjes continued-fraction step
$P_j(w)=(1-u_j w\,P_{j+1}(w))^{-1}$ \cite{stieltjes94,akhiezer65}.

To guarantee unconditional compactness and contractivity even when
$(m_j)$ is not a Stieltjes moment sequence, cap each pivot against the
remaining trace budget:
\begin{equation}\label{eq:cap}
  b_j=\min\!\left\{|u_j|,\; c-\sum_{i=0}^{j-1}b_i\right\}
  \qquad(j\in\N_0),
\end{equation}
with the empty sum at $j=0$ equal to $0$.
Induction immediately gives $b_j\ge 0$ and $\sum_{j=0}^\infty b_j\le c<1$.
On $\HH=\ell^2(\N_0)$ with standard orthonormal basis
$(\delta_k)_{k\ge0}$, define the lower-bidiagonal operator $L$ and the
tridiagonal Jacobi operator $J$ by
\begin{equation}\label{eq:LJ}
  L\delta_k=\sqrt{b_{2k}}\,\delta_k+\sqrt{b_{2k+1}}\,\delta_{k+1},
  \qquad J=LL^* .
\end{equation}
The squared column norms of $L$ sum to
$\sum_{k\ge0}(b_{2k}+b_{2k+1})=\sum_{j\ge0}b_j\le c$, so $L$ is
Hilbert--Schmidt with squared Hilbert--Schmidt norm
$\norm{L}_{\mathrm{HS}}^2=\sum_{k\ge0}\norm{L\delta_k}^2\le c$.
Consequently $J=LL^*$ is positive and trace class with
$\norm{J}\le\Tr J=\norm{L}_{\mathrm{HS}}^2\le c<1$. Explicitly,
\[
  J\delta_0=b_0\,\delta_0+\sqrt{b_0 b_1}\,\delta_1,
\]
and for every $k\ge 1$,
\[
  J\delta_k
  =\sqrt{b_{2k-2}b_{2k-1}}\,\delta_{k-1}
   +(b_{2k-1}+b_{2k})\,\delta_k
   +\sqrt{b_{2k}b_{2k+1}}\,\delta_{k+1},
\]
so $J$ is a symmetric tridiagonal Jacobi matrix with diagonal
$b_0,\,b_1+b_2,\,b_3+b_4,\dots$ and nearest-neighbor couplings
$\sqrt{b_{2k}b_{2k+1}}$. Unconditionally, some couplings may vanish;
under \eqref{eq:P} every coupling is strictly positive
(Proposition~\ref{prop:unitary}).

\subsection{Diagonal pinching onto the commutant of \texorpdfstring{$J$}{J}}

Write $\mathcal{B}(\HH)$ for the space of bounded linear operators on
$\HH$, with inner products linear in the second argument, and let
$C\in\mathcal{B}(\HH)$ be the rank-one seed operator
$Cu=c\ip{\delta_0}{u}\delta_0=c\,P_{\C\delta_0}u$. The next lemma characterizes the
diagonal pinching of $C$ onto the eigenspaces of $J$ purely in terms of
$J$ and $C$, without mentioning the eigenvalues or spectral projections
of $J$ in the defining condition.

\begin{lemma}[Commutator characterization of the diagonal pinching]
\label{lem:pinch}
Let $J\in\mathcal{B}(\HH)$ be compact and self-adjoint, let
$\{P_\lambda\}$ be the orthogonal projections onto the distinct
eigenspaces of $J$ (including $\lambda=0$ if $\ker J\ne\{0\}$), and
let $C=c\,P_{\C\delta_0}$ with $c\ge 0$. Then there is a unique bounded
operator $B\in\mathcal{B}(\HH)$ satisfying
\begin{equation}\label{eq:pinch}
  JB=BJ,\qquad
  C-B\in\overline{\{JZ-ZJ:Z\in\mathcal{B}(\HH)\}}^{\,\|\cdot\|}.
\end{equation}
Moreover, $B$ is given explicitly by the trace-norm convergent pinching
series
\begin{equation}\label{eq:pinch-series}
  B=\sum_\lambda P_\lambda C P_\lambda,\qquad
  B\ge 0,\qquad
  \Tr B=c.
\end{equation}
\end{lemma}

\begin{proof}
Because $J$ is compact and self-adjoint, the spectral projections
$P_\lambda$ are mutually orthogonal and sum strongly to $I$. Each block
$P_\lambda C P_\lambda$ is positive, has rank at most one, and has trace
$c\norm{P_\lambda\delta_0}^2$. Since
$\sum_\lambda c\norm{P_\lambda\delta_0}^2=c\norm{\delta_0}^2=c$, the
series $B:=\sum_\lambda P_\lambda C P_\lambda$ converges in trace norm
(hence in operator norm), satisfies $B\ge 0$, $\Tr B=c$, and commutes
with $J$.

To verify the commutator-closure condition in \eqref{eq:pinch}, let $F$
be any finite set of eigenvalues of $J$ and put
$P_F=\sum_{\lambda\in F}P_\lambda$. The off-diagonal compression
$P_F(C-B)P_F$ equals $JZ_F-Z_F J$ for the bounded operator
\[
  Z_F=\sum_{\substack{\lambda,\nu\in F\\\lambda\ne\nu}}
      \frac{P_\lambda C P_\nu}{\lambda-\nu}.
\]
Because $C-B$ is compact and $P_F\to I$ strongly as $F$ exhausts the
eigenvalues of $J$, we have $\norm{P_F(C-B)P_F-(C-B)}\to 0$, proving
existence. For uniqueness, observe that
$P_\lambda(JZ-ZJ)P_\lambda=\lambda P_\lambda Z P_\lambda-\lambda P_\lambda Z P_\lambda=0$
for every $Z\in\mathcal{B}(\HH)$ and every eigenvalue $\lambda$; by norm
continuity, every operator in the norm closure of commutators has zero
diagonal blocks. If $B'$ is any bounded solution of \eqref{eq:pinch},
then $JB'=B'J$ implies $B'=\sum_\lambda P_\lambda B' P_\lambda$ in the
strong operator topology, while
$P_\lambda(C-B')P_\lambda=0$ forces $P_\lambda B' P_\lambda=P_\lambda C P_\lambda$
for all $\lambda$, so $B'=B$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:pinch} requires no spectral-gap lower bound because
$Z_F$ need not stay uniformly bounded as $F$ grows. Conceptually,
$B=\sum_\lambda P_\lambda C P_\lambda$ is the unique conditional
expectation (diagonal pinching \cite{bhatia97,gohberg69}) of $C$ onto
the commutant $\{J\}'$, which also coincides with the ergodic average
$\lim_{\tau\to\infty}\frac{1}{2\tau}\int_{-\tau}^\tau e^{-\ii uJ}Ce^{\ii uJ}\dd u$
(convergent in trace norm: finite spectral truncations $P_F C P_F\to C$
in trace norm, each ergodic average is a trace-norm contraction, and
each off-diagonal block $P_\lambda C P_\nu$ with $\lambda\ne\nu$ decays
as $\sin(\tau(\lambda-\nu))/(\tau(\lambda-\nu))\to 0$).
\end{remark}

\subsection{Threshold-graded subspaces and the inverse graph}

Using $J$ from \eqref{eq:LJ} and $B$ from Lemma~\ref{lem:pinch}, define
the closed subspaces $E_j\subset\HH$ ($j\ge 1$) by
\begin{equation}\label{eq:grades}
\begin{aligned}
  E_1 &= (\ker J)^\perp,\\
  D_j &= (j-\tfrac12)J-B,\qquad
  E_j = E_1\cap\left(\operatorname{span}
        \bigcup_{\mu>0}\ker(D_j-\mu I)\right)^\perp
        \qquad(j\ge 2).
\end{aligned}
\end{equation}
The strict inequality $\mu>0$ matters only at an exact tie, which cannot
occur at integer multiplicities: under \eqref{eq:P}, the spectral ratio
of $B$ to $J$ takes positive integer values $d_t\in\N$, so placing the
thresholds at the half-integers $j-\tfrac12$ separates consecutive
integers $j-1$ and $j$ by a uniform midpoint margin. Conceptually, $E_j$
is simply the nonpositive spectral subspace of the compact self-adjoint
operator $D_j$ inside $E_1$, written in terms of positive eigenspaces
without invoking the spectral measure. Form the countable Hilbert direct
sum $\cE=\bigoplus_{j\ge 1}E_j$ (which is separable as a countable
direct sum of closed subspaces of $\HH=\ell^2(\N_0)$), and let
$X=P_{\cE}\bigl(\bigoplus_{j\ge 1}J\bigr)\big|_{\cE}$ be the compression
of the coordinatewise action of $J$ on $\bigoplus_{j\ge 1}\HH$ to $\cE$
(which coincides with the direct sum of restrictions
$\bigoplus_{j\ge 1}J|_{E_j}$ once Proposition~\ref{prop:uncond}(1)
proves that each $E_j$ reduces $J$). On $\cE$ and its Hilbert double
$\cE\oplus\cE$, define
\begin{equation}\label{eq:KYRH}
  K_0=X(I-\tfrac34 X)^{-1},\qquad
  Q=\sqrt{X(I-X)^{-1}},\qquad
  K=K_0\oplus K_0,
\end{equation}
and
\begin{equation}\label{eq:R-H}
  R(v,w)=(Qw,Qv),\qquad
  H=R^{-1}\quad\text{on }\Dom H=\ran R.
\end{equation}

\begin{proposition}[Unconditional operator properties]
\label{prop:uncond}
For every real sequence $(m_j)_{j\ge0}$, the operators constructed in
Section~\ref{sec:construction} satisfy:
\begin{enumerate}
\item The graded space $\cE$ (and hence $\cE\oplus\cE$) is separable,
      and each subspace $E_j$ ($j\ge 1$) reduces $J$, so
      $X=\bigoplus_{j\ge 1}J|_{E_j}$ is positive, injective, and trace
      class with $\norm{X}\le c<1$ and $\Tr X\le\Tr J+\Tr B\le 2c$.
\item The bounded inverses $(I-\tfrac34 X)^{-1}$ and $(I-X)^{-1}$ exist;
      $K=K_0\oplus K_0$ is positive, injective, and trace class with
      \[
        \Tr K\le\frac{2\Tr X}{1-\tfrac34 c}\le\frac{4c}{1-\tfrac34 c}.
      \]
\item The operator $R$ is compact, self-adjoint, and injective with
      dense range; its inverse $H=R^{-1}$ on $\Dom H=\ran R$ is
      self-adjoint with compact resolvent $H^{-1}=R$ at zero and dense
      linear span of eigenvectors.
\item The bounded operator $K$ maps $\cE\oplus\cE$ bijectively onto
      $\Dom H^2=\ran R^2$ and satisfies $K=(H^2+\tfrac14 I)^{-1}$, that
      is, $(H^2+\tfrac14 I)Kz=z$ for all $z\in\cE\oplus\cE$ and
      $K(H^2+\tfrac14 I)y=y$ for all $y\in\Dom H^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Because $J$ and $B$ are compact, self-adjoint, and commute
(Lemma~\ref{lem:pinch}), each $D_j=(j-\tfrac12)J-B$ is compact,
self-adjoint, and commutes with $J$. Consequently every eigenspace
$\ker(D_j-\mu I)$ is $J$-invariant, hence their closed linear span is
$J$-invariant, and by self-adjointness of $J$ its orthogonal complement
intersected with $E_1=(\ker J)^\perp$ reduces $J$. Thus
$X=\bigoplus_{j\ge 1}J|_{E_j}$ is positive and injective (if $J=0$ then
$\cE=\{0\}$ and injectivity holds vacuously), with
$\norm{X}\le\norm{J}\le c<1$.

To bound $\Tr X$, note that because each $E_j$ lies in
$E_1=(\ker J)^\perp$ and reduces $J$, we have the orthogonal
decomposition $E_j=\bigoplus_{\lambda>0}(E_j\cap V_\lambda)$, where
$V_\lambda=P_\lambda\HH$ is the eigenspace at a positive eigenvalue
$\lambda$ of $J$. Put $r_\lambda=\dim V_\lambda$ and
$\omega_\lambda=c\norm{P_\lambda\delta_0}^2$. Grade $E_1$ retains all
$r_\lambda$ dimensions of $V_\lambda$. On $V_\lambda$, $J$ acts as
$\lambda I$ and $B=P_\lambda C P_\lambda$ has eigenvalue
$\omega_\lambda$ along $P_\lambda\delta_0$ (if $P_\lambda\delta_0\ne 0$)
and $0$ on the orthogonal complement
$(P_\lambda\delta_0)^\perp\cap V_\lambda$. On that complement, $D_j$
acts as $(j-\tfrac12)\lambda>0$, so every direction there is orthogonal
to $E_j$ for $j\ge 2$. Along $P_\lambda\delta_0$, $D_j$ acts as
$(j-\tfrac12)\lambda-\omega_\lambda$, which is nonpositive precisely
when $j\le \omega_\lambda/\lambda+\tfrac12$; by self-adjointness of
$D_j$ on $\HH$, the vector $P_\lambda\delta_0$ is then orthogonal to
$\ker(D_j-\mu I)$ for every $\mu>0$, so it lies in $E_j$ precisely when
$j\le \omega_\lambda/\lambda+\tfrac12$. Hence the total number of
copies of $\lambda$ retained in grades $j\ge 2$ is
\begin{equation}\label{eq:extra}
  n_\lambda=\max\!\left\{0,\;\lfloor \omega_\lambda/\lambda+\tfrac12\rfloor-1\right\}
           \le\frac{\omega_\lambda}{\lambda}.
\end{equation}
(Indeed, if $q=\omega_\lambda/\lambda<\tfrac32$ then $n_\lambda=0\le q$,
while if $q\ge\tfrac32$ then $\lfloor q+\tfrac12\rfloor-1\le q-\tfrac12<q$.)
By Tonelli's theorem, summing over all grades and positive eigenvalues
yields
\[
  \Tr X=\sum_{j\ge 1}\Tr(J|_{E_j})
       =\sum_{\lambda>0}\lambda(r_\lambda+n_\lambda)
       \le\sum_{\lambda>0}\lambda r_\lambda+\sum_{\lambda>0}\omega_\lambda
       \le\Tr J+\Tr B\le 2c.
\]

(2)~Since $0\le X\le cI$ with $c<1$, the operators
$(I-\tfrac34 X)^{-1}$ and $(I-X)^{-1}$ are bounded and positive, and
$0\le K_0\le(1-\tfrac34 c)^{-1}X$. Thus $K=K_0\oplus K_0$ is positive,
injective, and trace class with
$\Tr K=2\Tr K_0\le 2(1-\tfrac34 c)^{-1}\Tr X\le 4c/(1-\tfrac34 c)$.

(3)~Because $X$ is compact, positive, and injective with $\norm{X}<1$,
the operator $Q=\sqrt{X(I-X)^{-1}}$ is compact, positive, and injective,
so the off-diagonal swap $R(v,w)=(Qw,Qv)$ is compact, self-adjoint, and
injective on $\cE\oplus\cE$. Therefore $(\ran R)^\perp=\ker R=\{0\}$, so
$\Dom H=\ran R$ is dense. The graph of $H=R^{-1}$ is
$\{(Ru,u):u\in\cE\oplus\cE\}$. A pair $(p,q)$ lies in the graph of
$H^*$ if and only if $\ip{u}{p}=\ip{Ru}{q}=\ip{u}{Rq}$ for all $u$,
which holds if and only if $p=Rq$, i.e., $(p,q)$ lies in the graph of
$H$. Hence $H=H^*$ with compact resolvent $H^{-1}=R$ (and hence compact
resolvent $(H-zI)^{-1}$ at every $z\in\C\setminus\sigma(H)$ by the first
resolvent identity). Since $R$ is compact and self-adjoint, its
eigenvectors form an orthonormal basis of $\cE\oplus\cE$ (vacuously when
$\cE=\{0\}$) and are eigenvectors of $H$ with reciprocal eigenvalues, so
the eigenvectors of $H$ span densely.

(4)~Set $W=I+\tfrac14 R^2$. Because $R^2=Q^2\oplus Q^2$ and
$Q^2=X(I-X)^{-1}$, the scalar identity
\[
  \frac{x/(1-x)}{1+\frac14 x/(1-x)}=\frac{x}{1-\tfrac34 x}
  \qquad(0\le x<1)
\]
gives $K=R^2 W^{-1}$. Since $\Dom H^2=\ran R^2$ and
$(H^2+\tfrac14 I)R^2 u=Wu$ for all $u\in\cE\oplus\cE$, substituting
$u=W^{-1}z$ gives $Kz\in\Dom H^2$ and $(H^2+\tfrac14 I)Kz=z$; for any
$y=R^2 u\in\Dom H^2$, $K(H^2+\tfrac14 I)y=R^2 W^{-1}Wu=y$.
\end{proof}

Proposition~\ref{prop:uncond} completes the unconditional half of
Theorem~\ref{thm:main}.

\section{Equivalence of the One-Sided Prime Bound and the Riemann Hypothesis}
\label{sec:equiv}

We now bring in the completed Riemann zeta function to show that the
one-sided prime-sum bound \eqref{eq:P} is logically equivalent to the
Riemann hypothesis. The proof follows the classical Landau--Ingham
oscillation paradigm \cite{ingham32}, using Riemann's positive Gaussian
theta kernel to annihilate all zeros simultaneously and then dividing
out a hypothetical off-line zero of arbitrary order.

\subsection{The completed zeta function and an exact formula for \texorpdfstring{$A(x)$}{A(x)}}

Define the completed zeta function and its centered (unrotated) version
by
\begin{equation}\label{eq:xi-def}
  \xi(s)=\tfrac12 s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad
  \Xi(z)=\xi(\tfrac12+z).
\end{equation}
Here $\Xi$ is even and entire of order one with $\xi(0)=\xi(1)=\tfrac12$
\cite{dlmf}. Its zeros $\lambda_\rho=\rho-\tfrac12$ correspond to the
distinct nontrivial zeros $\rho$ of $\zeta(s)$ in the critical strip
$0<\re\rho<1$, with orders $d_\rho=\ord_\rho\zeta$. None is real: on
$0<s<1$ the alternating Dirichlet series $\sum_{n\ge 1}(-1)^{n-1}n^{-s}$
is strictly positive and $1-2^{1-s}\ne 0$.

By the Riemann--von Mangoldt zero-counting asymptotic
$N(T)=\frac{T}{2\pi}\log\frac{T}{2\pi e}+O(\log T)$ \cite{bw24,dlmf}
(where $N(T)$ counts nontrivial zeros with $0<\im\rho\le T$, including
multiplicities), we have both $N(T)\to\infty$ (so $\zeta$ has
infinitely many nontrivial zeros) and $N(T)=O(T\log(2+T))$, whence
$\sum_\rho d_\rho/|\lambda_\rho|^2<\infty$. In the genus-one Hadamard factorization of $\Xi$, absolute convergence
of the product ($\sum_\rho d_\rho/|\lambda_\rho|^2<\infty$) allows
pairing each zero $\rho$ ($\im\rho>0$) with $1-\rho$
($\lambda_{1-\rho}=-\lambda_\rho$, of the same order $d_\rho$); opposite
exponential factors cancel and evenness removes the remaining linear
exponential, giving the locally uniformly convergent product
\begin{equation}\label{eq:hadamard}
  \Xi(z)=\Xi(0)\prod_{\im\rho>0}
         \left(1-\frac{z^2}{\lambda_\rho^2}\right)^{d_\rho}.
\end{equation}
Differentiating the Euler product of $\zeta(s)$ in $\re s>1$ yields
$-\zeta'(s)/\zeta(s)=\sum_{n\ge 2}\Lambda(n)n^{-s}$, and comparing with
\eqref{eq:D-def} gives
\begin{equation}\label{eq:xi-D}
  \frac{\xi'(\tfrac12+a)}{\xi(\tfrac12+a)}=2aD(a)
  \qquad(\re a>\tfrac12).
\end{equation}

\begin{lemma}[Exact explicit formula for $A(e^t)$]
\label{lem:exact-q}
Put $g(t)=A(e^t)$ for $t\ge 0$ and $g(t)=0$ for $t<0$, and set
$q(t)=e^{-t/2}g(t)$ for $t\in\R$. With
$c_\rho=d_\rho/[\rho(1-\rho)]$, the series $\sum_\rho |c_\rho|$
converges, and
\begin{equation}\label{eq:q-exp}
  q(t)=\sum_\rho c_\rho e^{\lambda_\rho t}+O(e^{-t/2})
  \qquad(t\in\R),
\end{equation}
where the sum runs over all distinct nontrivial zeros $\rho$ of $\zeta$.
\end{lemma}

\begin{proof}
Since $|\lambda_\rho|$ is bounded away from $0$, we have
$|\rho(1-\rho)|=|\tfrac14-\lambda_\rho^2|\asymp|\lambda_\rho|^2$, so
$\sum_\rho d_\rho/|\lambda_\rho|^2<\infty$ gives
$\sum_\rho|c_\rho|<\infty$. Moreover, for $x\ge 1$,
$\sum_{n\le x}\Lambda(n)/n\le\sum_{n\le x}(\log n)/n\ll(\log x)^2$, so
$|g(t)|\ll(1+t^2)e^t$ for $t\ge 0$, ensuring absolute convergence of the
Laplace integral below for $\re s>1$.

Writing $u_+=\max(u,0)$, for $\re s>1$ the Laplace transform on
$[0,\infty)$ of $(e^t/n-1)_+$ is $n^{-s}/[s(s-1)]$. Using \eqref{eq:defA}
and \eqref{eq:xi-D}, we compute
\[
  s(s-1)\int_0^\infty g(t)e^{-st}\dd t=\alpha(s)-\frac{\xi'(s)}{\xi(s)},
  \qquad
  \alpha(s)=\frac1s-1+(1+\Eul)s+\frac{\psi(s/2)-\log\pi}{2}.
\]
The Laurent expansion $\zeta(s)=(s-1)^{-1}+\Eul+O(s-1)$ gives
$\alpha(1)=\xi'(1)/\xi(1)$. Subtracting $\alpha(1)=\xi'(1)/\xi(1)$ and
applying the partial-fraction expansion of $\psi$ \cite{dlmf},
$\tfrac12(\psi(s/2)-\psi(1/2))=\sum_{j\ge0}(\frac{1}{2j+1}-\frac{1}{2j+s})$,
the $j=0$ term cancels $\frac1s-1$. On the zeta side, logarithmic
differentiation of \eqref{eq:hadamard} yields the paired sum
$\xi'(s)/\xi(s)=\sum_{\im\rho>0}d_\rho\bigl(\frac{1}{s-\rho}+\frac{1}{s-(1-\rho)}\bigr)$;
after subtracting its value at $s=1$, each individual term
$\frac{1}{1-\rho}-\frac{1}{s-\rho}=\frac{s-1}{(1-\rho)(s-\rho)}$ has
magnitude $O_s(|\lambda_\rho|^{-2})$ and is therefore absolutely
summable over all nontrivial zeros $\rho$, giving
\[
  \frac{\xi'(1)}{\xi(1)}-\frac{\xi'(s)}{\xi(s)}
  =\sum_\rho d_\rho\left(\frac{1}{1-\rho}-\frac{1}{s-\rho}\right)
  =s(s-1)\sum_\rho\frac{d_\rho}{s(1-\rho)(s-\rho)}.
\]
Dividing by $s(s-1)$ yields, for $\re s>1$,
\[
  \int_0^\infty g(t)e^{-st}\dd t
  =\frac{1+\Eul}{s}
   +\sum_{j\ge 1}\frac{1}{(2j+1)s(s+2j)}
   +\sum_\rho\frac{d_\rho}{s(1-\rho)(s-\rho)}.
\]
Since $\sum_\rho|c_\rho|<\infty$ and $|e^{\rho t}-1|\le e^t+1$ on
$[0,\infty)$, the series $\sum_\rho c_\rho(e^{\rho t}-1)$ converges
uniformly on compact subsets of $[0,\infty)$ to a continuous function of
growth $O(e^t)$, while
$\int_0^\infty c_\rho(e^{\rho t}-1)e^{-st}\dd t=d_\rho/[s(1-\rho)(s-\rho)]$
for $\re s>1$. Because $g(t)=A(e^t)$ is also continuous on $[0,\infty)$
(the summand $x/n-1$ vanishes at $x=n$) with $|g(t)|\ll(1+t^2)e^t$,
Fubini's theorem and uniqueness of the Laplace transform give
\[
  g(t)=1+\Eul+\sum_{j\ge 1}\frac{1-e^{-2jt}}{2j(2j+1)}
       +\sum_\rho c_\rho(e^{\rho t}-1)
  \qquad(t\ge 0).
\]
Multiplying by $e^{-t/2}$ establishes \eqref{eq:q-exp} for $t\ge 0$
(every $t$-independent term and the decaying $e^{-2jt}$ sum are absorbed
into $O(e^{-t/2})$). For $t<0$, one has $q(t)=0$, while every
nontrivial zero satisfies $|\re\lambda_\rho|<\tfrac12$, so
$\re(\lambda_\rho t)\le\tfrac12|t|=-t/2$; thus
$\bigl|\sum_\rho c_\rho e^{\lambda_\rho t}\bigr|\le(\sum_\rho|c_\rho|)e^{-t/2}$,
and \eqref{eq:q-exp} holds on all of $\R$.
\end{proof}

\subsection{Riemann's positive theta kernel and zero annihilation}

Let $\theta(y)=\sum_{n\ge 1}e^{-\pi n^2 y}$ ($y>0$) and define Riemann's
symmetric kernel
\begin{equation}\label{eq:k-def}
  k(v)=e^{-v/2}(\partial_v^2-\partial_v)\theta(e^{-2v})
  \qquad(v\in\R).
\end{equation}

\begin{lemma}[Properties of the theta kernel $k$]
\label{lem:theta}
The function $k$ is even, strictly positive on $\R$, and satisfies the
double-exponential bound
\begin{equation}\label{eq:k-tail}
  k(v)\asymp\exp\!\left(\tfrac92|v|-\pi e^{2|v|}\right)
  \qquad(v\in\R).
\end{equation}
Its bilateral Laplace transform is $\Xi(z)$ everywhere on $\C$:
\begin{equation}\label{eq:k-laplace}
  \int_\R k(v)e^{-zv}\dd v=\Xi(z)
  \qquad(z\in\C).
\end{equation}
Consequently, the convolution $(k*q)(t)=\int_\R k(v)q(t-v)\dd v$
annihilates every zero term in \eqref{eq:q-exp} and satisfies
\begin{equation}\label{eq:kq}
  (k*q)(t)=O(e^{-t/2})
  \qquad(t\in\R).
\end{equation}
\end{lemma}

\begin{proof}
Setting $\alpha_n(v)=\pi n^2 e^{-2v}$, direct differentiation gives
$(\partial_v^2-\partial_v)e^{-\alpha_n}=2\alpha_n(2\alpha_n-3)e^{-\alpha_n}$.
For $v\le 0$ we have $\alpha_n(v)\ge\pi>\tfrac32$, so every term is
strictly positive.
By Poisson summation for the Gaussian \cite{dlmf},
$\theta(e^{-2v})=\tfrac12(e^v-1)+e^v\theta(e^{2v})$. The operator
$\partial_v^2-\partial_v$ annihilates $\tfrac12(e^v-1)$, and expanding
$(\partial_v^2-\partial_v)(e^v\theta(e^{2v}))$ shows $k(v)=k(-v)$.
Thus $k>0$ on $\R$. For $v\le 0$, comparing the $n\ge 2$ terms against
the $n=1$ term yields a relative ratio bounded by a constant times
$\sum_{n\ge 2}n^4 e^{-\pi(n^2-1)}$, giving \eqref{eq:k-tail}.

For $s=\tfrac12+z$ with $\re s>1$, integrate twice by parts in
$\int_\R e^{-sv}(\partial_v^2-\partial_v)\theta(e^{-2v})\dd v$: at
$+\infty$ both $\theta(e^{-2v})$ and its first derivative are $O(e^v)$,
while at $-\infty$ they decay doubly exponentially. Substituting
$y=e^{-2v}$ ($\dd v=-\tfrac12\dd y/y$) yields
\[
  \int_\R k(v)e^{-zv}\dd v
  =s(s-1)\int_\R e^{-sv}\theta(e^{-2v})\dd v
  =\frac12 s(s-1)\int_0^\infty y^{s/2}\theta(y)\frac{\dd y}{y}
  =\xi(s)=\Xi(z).
\]
By \eqref{eq:k-tail}, the integral defines an entire function of $z$, so
\eqref{eq:k-laplace} holds on all of $\C$ by analytic continuation.
Finally, convolving \eqref{eq:q-exp} with $k$ is justified by
$\sum_\rho|c_\rho|<\infty$ and $\int_\R k(v)e^{|v|/2}\dd v<\infty$:
each zero term integrates to $c_\rho\Xi(\lambda_\rho)e^{\lambda_\rho t}=0$,
while the remainder $O(e^{-(t-v)/2})$ integrates to
$e^{-t/2}O(\int_\R k(v)e^{v/2}\dd v)=O(e^{-t/2})$, proving \eqref{eq:kq}.
\end{proof}

\subsection{Proof of equivalence}

\begin{proposition}[Equivalence of \eqref{eq:P} and the Riemann hypothesis]
\label{prop:equiv}
Assumption \eqref{eq:P} holds if and only if every nontrivial zero
$\rho$ of $\zeta(s)$ satisfies $\re\rho=\tfrac12$.
\end{proposition}

\begin{proof}
\emph{Sufficiency ($\text{RH}\Rightarrow\eqref{eq:P}$).}
If every nontrivial zero satisfies $\re\rho=\tfrac12$, then
$\re\lambda_\rho=0$ for all $\rho$, so \eqref{eq:q-exp} and
$\sum_\rho|c_\rho|<\infty$ give $q(t)=O(1)$ for $t\ge 0$, i.e.,
$A(x)=O(\sqrt{x})$, which implies \eqref{eq:P} for every $\eps>0$.

\emph{Necessity ($\eqref{eq:P}\Rightarrow\text{RH}$).}
Suppose for contradiction that $\zeta(s)$ has an off-line zero; by
functional-equation symmetry we may fix a zero $\rho$ with
$\lambda=\rho-\tfrac12$, $\delta=\re\lambda>0$, and order $d=d_\rho$.
No assumption about a rightmost zero is needed. Define filters $f_j$
($0\le j\le d$) starting from $f_0=k$ by
\[
  f_{j+1}(v)=e^{\lambda v}\int_{-\infty}^v e^{-\lambda u}f_j(u)\dd u
  \qquad(0\le j<d).
\]
We claim inductively that $|f_j|\le C_j k$ on $\R$ and that the
bilateral Laplace transform of $f_j$ is $\Xi(z)/(z-\lambda)^j$. The
base case $j=0$ is Lemma~\ref{lem:theta}. For $j<d$, the transform of
$f_j$ vanishes at $z=\lambda$, so
$\int_{-\infty}^\infty e^{-\lambda u}f_j(u)\dd u=0$, and hence for
$v\ge 0$ we may rewrite
$f_{j+1}(v)=-e^{\lambda v}\int_v^\infty e^{-\lambda u}f_j(u)\dd u$.
Thus for every $v\in\R$ we integrate strictly outward from $v$ toward
$\pm\infty$: writing $r=|u-v|\ge 0$, we have $|u|=|v|+r$,
$e^{2|u|}-e^{2|v|}=e^{2|v|}(e^{2r}-1)\ge e^{2r}-1$, and
$|e^{\lambda(v-u)}|\le e^{\delta r}<e^{r/2}$. By \eqref{eq:k-tail} and
the inductive bound $|f_j|\le C_j k$,
\[
  \frac{|f_{j+1}(v)|}{k(v)}
  \ll_j \int_0^\infty \exp\!\big(5r-\pi(e^{2r}-1)\big)\dd r<\infty,
\]
giving $|f_{j+1}|\le C_{j+1}k$. Taking the bilateral Laplace transform
of $f_{j+1}'-\lambda f_{j+1}=f_j$ (integrating by parts, justified since
$|f_j|,|f_{j+1}|,|f_{j+1}'|\ll_j k$) gives
$(z-\lambda)\int_\R f_{j+1}(v)e^{-zv}\dd v=\Xi(z)/(z-\lambda)^j$.
Dividing by $z-\lambda$ yields the claimed transform for $z\ne\lambda$,
and hence at $z=\lambda$ by continuity since both sides are entire
($j+1\le d$), completing the induction.

Now convolve $f_d$ with \eqref{eq:q-exp}. Because $\Xi(z)/(z-\lambda)^d$
vanishes at every zero $\lambda_{\rho'}\ne\lambda$ and takes the nonzero
value $\Xi^{(d)}(\lambda)/d!$ at $\lambda$, we obtain
\[
  (f_d*q)(t)=c_\rho\frac{\Xi^{(d)}(\lambda)}{d!}e^{\lambda t}+O_\rho(e^{-t/2}).
\]
Since $|f_d|\le C_d k$ and $|e^{\lambda t}|=e^{\delta t}$, this forces
$(k*|q|)(t)\gg_\rho e^{\delta t}$ for all sufficiently large $t$.
Using $2q_+=|q|+q$ together with \eqref{eq:kq} gives
\begin{equation}\label{eq:kq-lower}
  (k*q_+)(t)\gg_\rho e^{\delta t}
  \qquad(t\text{ sufficiently large}).
\end{equation}

On the other hand, choose $0<\eps<\min(\eps_0,\delta)$ in \eqref{eq:P}.
For arbitrarily large $Y$ given by \eqref{eq:P}, put $L_Y=\log Y$ and
$t=\tfrac54 L_Y$. When $|v|\le\tfrac14 L_Y$, we have
$t-v\in[L_Y,\tfrac32 L_Y]$, so $e^{t-v}\in[Y,Y^{3/2}]$ and \eqref{eq:P}
yields $q_+(t-v)\le e^{\eps(t-v)}$; since $\eps<\delta<\tfrac12$,
\[
  \int_{|v|\le L_Y/4}k(v)q_+(t-v)\dd v
  \le e^{\eps t}\int_\R k(v)e^{|v|/2}\dd v
  =O(e^{\eps t}).
\]
Outside $|v|\le\tfrac14 L_Y$, Lemma~\ref{lem:exact-q} gives
$q_+(t-v)\ll e^{(t+|v|)/2}$ (trivially when $t-v<0$, where $q_+=0$),
so by \eqref{eq:k-tail} the tail integral over $|v|>\tfrac14 L_Y$ is
$O\bigl(e^{5L_Y/8}\int_{L_Y/4}^\infty \exp(5v-\pi e^{2v})\dd v\bigr)=o(1)$
as $L_Y\to\infty$. Thus $(k*q_+)(t)=O(e^{\eps t})$ along arbitrarily
large $t=\tfrac54\log Y$, contradicting \eqref{eq:kq-lower} since
$\eps<\delta$.
\end{proof}

\section{Moment Representation, Bidiagonalization, and Uncapped Jacobi Equivalence}
\label{sec:jacobi-id}

Throughout Sections~\ref{sec:jacobi-id} and~\ref{sec:spectrum} we assume
\eqref{eq:P}, so by Proposition~\ref{prop:equiv} every nontrivial zero
of $\zeta(s)$ lies on the critical line $\re s=\tfrac12$. Let $\Cyc$ be
the infinite set of distinct positive ordinates $t>0$ of nontrivial
zeros $\tfrac12+\ii t$, and for each $t\in\Cyc$ set
\begin{equation}\label{eq:dt-xt}
  d_t=\ord_{1/2+\ii t}\zeta\in\N,\qquad
  x_t=\frac{1}{1+t^2}\in(0,1).
\end{equation}
The numbers $x_t$ are pairwise distinct, and conjugation symmetry gives
$\ord_{1/2-\ii t}\zeta=d_t$.

\subsection{Prime samples as spectral moments}

\begin{lemma}[Spectral moment formula and $c=m_0<1$]
\label{lem:moments}
Under \eqref{eq:P}, for every $a>\tfrac12$ and every $j,n\in\N_0$,
\begin{equation}\label{eq:D-partial}
  D(a)=\sum_{t\in\Cyc}\frac{d_t}{a^2+t^2},
  \qquad
  F_j(n)=\sum_{t\in\Cyc}\frac{d_t x_t^{j+1}}{1-w_n x_t},
  \qquad
  m_j=\sum_{t\in\Cyc}d_t x_t^{j+1}.
\end{equation}
Moreover,
\begin{equation}\label{eq:m0-bound}
  0<m_0<\frac{\xi'(1)}{\xi(1)}=1+\frac{\Eul}{2}-\log(2\sqrt\pi)<1,
\end{equation}
so the normalization constant in Section~\ref{sec:construction} is
$c=m_0$.
\end{lemma}

\begin{proof}
Since $\lambda_\rho^2=-t^2$ for $\rho=\tfrac12+\ii t$, taking the
logarithmic derivative of \eqref{eq:hadamard} and using \eqref{eq:xi-D}
gives $D(a)=\Xi'(a)/(2a\Xi(a))=\sum_{t\in\Cyc}d_t/(a^2+t^2)$ for
$a>\tfrac12$. Every summand is positive and strictly decreasing in
$a>0$, so letting $a\downarrow\tfrac12$ (by monotone convergence, with
$\Cyc\ne\emptyset$) gives
$0<m_0=D(1)<\lim_{a\downarrow 1/2}D(a)=\sum_{t\in\Cyc}d_t/(\tfrac14+t^2)=\xi'(1)/\xi(1)$.
From the proof of
Lemma~\ref{lem:exact-q} and $\psi(\tfrac12)=-\Eul-2\log 2$ \cite{dlmf},
$\xi'(1)/\xi(1)=1+\tfrac12\Eul-\log(2\sqrt\pi)\approx 0.0231<1$,
proving \eqref{eq:m0-bound} and $c=m_0$.

Substituting $a=\sqrt{1-w_n}$ into $D(a)$ gives
$F_0(n)=\sum_{t\in\Cyc}d_t/(1-w_n+t^2)=\sum_{t\in\Cyc}d_t x_t/(1-w_n x_t)$.
Since $0<w_n\le\tfrac12$ and $0<x_t<1$, each summand of $F_j(n)$ is
bounded by $2d_t x_t$, whose sum over $t\in\Cyc$ is $2c<\infty$.
Inductively, dominated convergence yields
$m_j=\lim_{n\to\infty}F_j(n)=\sum_{t\in\Cyc}d_t x_t^{j+1}$, and
subtracting $m_j$ and dividing by $w_n$ produces the formula for
$F_{j+1}(n)$.
\end{proof}

\subsection{Alternating bidiagonalization and first-return walks}

On $\ell^2(\Cyc)$, with standard orthonormal basis $(e_t)_{t\in\Cyc}$,
let $T$ be the positive diagonal multiplication
operator $(Tu)(t)=\sqrt{x_t}\,u(t)$, and define the unit vector
$v_0\in\ell^2(\Cyc)$ by $v_0(t)=\sqrt{d_t x_t/c}$.

\begin{lemma}[Golub--Kahan bidiagonalization \cite{gk65} and S-fraction identification]
\label{lem:bidiag}
Under \eqref{eq:P}:
\begin{enumerate}
\item The vector $v_0$ is cyclic for $T^2$.
\item Defining $(a_j)_{j\ge0}$ and $(v_j)_{j\ge0}$ recursively (with
      $a_{-1}v_{-1}:=0$) by
      \begin{equation}\label{eq:alt-rec}
        h_j=Tv_j-a_{j-1}v_{j-1},\qquad
        a_j=\norm{h_j},\qquad
        v_{j+1}=\frac{h_j}{a_j},
      \end{equation}
      one has $a_j>0$ for every $j\ge0$, and both the even family
      $(v_{2k})_{k\ge0}$ and the odd family $(v_{2k+1})_{k\ge0}$ are
      orthonormal bases of $\ell^2(\Cyc)$.
\item The Stieltjes continued-fraction pivots of
      \eqref{eq:cf-step} satisfy $u_j=a_j^2>0$ for every $j\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~For any fixed $t_0\in\Cyc$ and any $t\in\Cyc$, we have $x_t\in(0,1)$,
so $0<1-(x_t-x_{t_0})^2\le 1$ with equality if and only if $t=t_0$. By
dominated convergence, the polynomial vectors
$[I-(T^2-x_{t_0} I)^2]^n v_0$ converge in $\ell^2(\Cyc)$ to
$v_0(t_0)e_{t_0}$, and $v_0(t_0)>0$. Hence
$\operatorname{span}\{T^{2n}v_0:n\ge0\}$ is dense in $\ell^2(\Cyc)$.

(2)~We verify by induction on $j$ that $a_j>0$ and that $v_{j+1}$ is
orthogonal to all earlier $v_i$ ($0\le i\le j$) of the same parity as
$j+1$ (i.e., opposite parity to $j$). For any such $i$, moving the
self-adjoint operator $T$ gives
\[
  \ip{v_i}{h_j}
  =\ip{Tv_i}{v_j}-a_{j-1}\ip{v_i}{v_{j-1}}
  =\ip{a_{i-1}v_{i-1}+a_i v_{i+1}}{v_j}-a_{j-1}\ip{v_i}{v_{j-1}}.
\]
If $i<j-1$, then $i+1<j$, so every inner product vanishes by the
induction hypothesis; if $i=j-1$, then $a_{j-2}\ip{v_{j-2}}{v_j}=0$
(by $a_{-1}v_{-1}=0$ for $j=1$, and by the induction hypothesis for
$j\ge 2$), while the remaining two terms cancel because
$a_{j-1}\ip{v_j}{v_j}-a_{j-1}\ip{v_{j-1}}{v_{j-1}}=0$. If $h_j=0$, then
$\operatorname{span}\{v_0,\dots,v_j\}$ would be finite-dimensional,
$T$-invariant, and contain $v_0$, contradicting cyclicity of $v_0$ for
$T^2$ and the infinitude of $\Cyc$. Hence $a_j>0$ for all $j\ge0$.
Because $\operatorname{span}\{v_{2k}:k\ge0\}$ contains all $T^{2n}v_0$,
the even orthonormal family is complete. The closure of the odd span
contains $T(\operatorname{span}\{v_{2k}\})$, which is dense since
$T=T^*$ and $\ker T=\{0\}$, so the odd orthonormal family is also a
basis.

(3)~Let $r_{j,n}$ denote the total weight of nearest-neighbor walks on
$\N_0$ of length $2n$ from $j$ back to $j$ staying at sites $\ge j$,
where crossing the edge $\{k,k+1\}$ in either direction contributes a
factor $a_k$ and the empty walk has weight $r_{j,0}=1$. Expanding
$Tv_k=a_{k-1}v_{k-1}+a_k v_{k+1}$ repeatedly in \eqref{eq:alt-rec} shows
that after $2n$ steps all endpoints are even; taking the inner product
with $v_0$ in the even orthonormal basis gives
\[
  r_{0,n}=\ip{v_0}{T^{2n}v_0}
         =\frac1c\sum_{t\in\Cyc}d_t x_t^{n+1}
         =\frac{m_n}{c}=p^{(0)}_n.
\]
Splitting any nonempty returning walk from $j$ to $j$ at its first
return to $j$ decomposes it into a step $j\to j+1$ (factor $a_j$), a
returning walk of length $2i$ based at $j+1$ staying $\ge j+1$ (weight
$r_{j+1,i}$), a step $j+1\to j$ (factor $a_j$), and a remaining walk of
length $2(n-i)$ from $j$ to $j$ staying $\ge j$ (weight $r_{j,n-i}$).
Hence
\[
  r_{j,n+1}=a_j^2\sum_{i=0}^n r_{j,n-i}\,r_{j+1,i}
  \qquad(j,n\in\N_0).
\]
In particular, $r_{j,1}=a_j^2>0$, and isolating the $i=n$ term (using
$r_{j,0}=1$) reproduces \eqref{eq:cf-step} verbatim:
$r_{j+1,n}=r_{j,n+1}/a_j^2-\sum_{i=0}^{n-1}r_{j,n-i}r_{j+1,i}$.
Induction on $j$ therefore gives $p^{(j)}_n=r_{j,n}$ and $u_j=a_j^2>0$
for all $j\ge 0$.
\end{proof}

\subsection{Bessel's inequality and unitary equivalence}

\begin{proposition}[The trace cap is inactive; unitary identification of $J$]
\label{prop:unitary}
Under \eqref{eq:P}, the bidiagonalization weights satisfy
\begin{equation}\label{eq:bessel}
  \sum_{j=0}^\infty a_j^2=\sum_{t\in\Cyc}x_t\le c,
\end{equation}
so the cap \eqref{eq:cap} never alters any parameter: $b_j=a_j^2>0$ for
every $j\ge 0$. Defining unitary operators
$V_e,V_o:\HH\to\ell^2(\Cyc)$ by $V_e\delta_k=v_{2k}$ and
$V_o\delta_k=v_{2k+1}$, one has $TV_o=V_e L$ and
\begin{equation}\label{eq:J-unitary}
  V_e J V_e^*=T^2=\diag(x_t)_{t\in\Cyc},\qquad
  (V_e\delta_0)(t)=\sqrt{\frac{d_t x_t}{c}}.
\end{equation}
\end{proposition}

\begin{proof}
For each $k\ge 0$, the alternating recurrence \eqref{eq:alt-rec} gives
$Tv_{2k}=a_{2k-1}v_{2k-1}+a_{2k}v_{2k+1}$ (with $a_{-1}=0$). Because
$(v_{2k+1})_{k\ge 0}$ is orthonormal,
$\norm{Tv_{2k}}^2=a_{2k-1}^2+a_{2k}^2$, so summing over $0\le k\le N$
counts each $a_j^2$ ($0\le j\le 2N$) exactly once. By Bessel's
inequality for the orthonormal even basis $(v_{2k})_{k\ge 0}$,
\[
  \sum_{j=0}^{2N}a_j^2
  =\sum_{k=0}^N\norm{Tv_{2k}}^2
  =\sum_{t\in\Cyc}x_t\sum_{k=0}^N|v_{2k}(t)|^2
  \le\sum_{t\in\Cyc}x_t
  \le\sum_{t\in\Cyc}d_t x_t=c.
\]
Letting $N\to\infty$ and applying Parseval's identity (by completeness
of $(v_{2k})$) together with monotone convergence yields
\eqref{eq:bessel}. Since $u_j=a_j^2>0$ (Lemma~\ref{lem:bidiag}) and
$\sum_{i=0}^j a_i^2\le c$ for every $j$, induction in \eqref{eq:cap}
immediately gives $b_j=a_j^2$ for all $j\ge 0$.

By Lemma~\ref{lem:bidiag}(2), $V_e$ and $V_o$ are unitary. For every
$k\ge 0$, using $b_j=a_j^2$ in \eqref{eq:LJ} and \eqref{eq:alt-rec}
gives
\[
  TV_o\delta_k=Tv_{2k+1}=a_{2k}v_{2k}+a_{2k+1}v_{2k+2}
              =V_e\big(\sqrt{b_{2k}}\,\delta_k+\sqrt{b_{2k+1}}\,\delta_{k+1}\big)
              =V_e L\delta_k,
\]
so $TV_o=V_e L$. Taking adjoints gives $V_o^*T=L^*V_e^*$, and composing
$(TV_o)(V_o^*T)=(V_e L)(L^*V_e^*)$ yields $T^2=V_e LL^* V_e^*=V_e J V_e^*$.
Finally, $V_e\delta_0=v_0$ gives the second identity in
\eqref{eq:J-unitary}.
\end{proof}

Notice that $J$ has simple point spectrum $\{x_t:t\in\Cyc\}$ (with
$0\in\sigma(J)$ as an accumulation point) and trace
$\Tr J=\sum_{t\in\Cyc}x_t$; the shortfall
$c-\Tr J=\sum_{t\in\Cyc}(d_t-1)x_t$ is precisely the spectral weight of
the repeated multiplicities that the graded space restores next.

\section{Multiplicity Recovery and Proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}
\label{sec:spectrum}

\subsection{Extracting exact integer orders across grades}

\begin{proposition}[Spectral identification of the graded operator $X$]
\label{prop:X-spec}
Under \eqref{eq:P}, let
$\mathcal{S}=\{(t,j):t\in\Cyc,\; 1\le j\le d_t\}$. Then there is a
unitary operator $U:\cE\to\ell^2(\mathcal{S})$ intertwining $X$ on $\cE$
with the diagonal multiplication operator
$\diag(x_t)_{(t,j)\in\mathcal{S}}$ on $\ell^2(\mathcal{S})$, i.e.,
$UXU^*=\diag(x_t)_{(t,j)\in\mathcal{S}}$. In particular, each $x_t$ is
an eigenvalue of $X$ of exact geometric multiplicity $d_t$, and
$\Tr X=c$.
\end{proposition}

\begin{proof}
By \eqref{eq:J-unitary}, $V_e J V_e^*=\diag(x_t)$ has distinct positive
eigenvalues $x_t$ ($t\in\Cyc$) and trivial kernel, so $E_1=\HH$.
Moreover, $c|(V_e\delta_0)(t)|^2=d_t x_t$, so by Lemma~\ref{lem:pinch},
\[
  V_e B V_e^*=\diag(d_t x_t)_{t\in\Cyc},\qquad
  V_e D_j V_e^*=\diag\!\big((j-\tfrac12-d_t)x_t\big)_{t\in\Cyc}
  \qquad(j\ge 2).
\]
Because $d_t$ is a positive integer and $x_t>0$, the diagonal entry
$(j-\tfrac12-d_t)x_t$ is strictly positive if and only if $j>d_t$, and
strictly negative if and only if $j\le d_t$ (an exact zero cannot
occur). By \eqref{eq:grades}, the unitary $V_e$ maps $E_j$ onto the
closed coordinate subspace
$\{u\in\ell^2(\Cyc):u(t)=0\text{ whenever }d_t<j\}$ for every $j\ge 1$.
Applying $V_e$ grade by grade and restricting to the nonzero coordinates
$(t,j)\in\mathcal{S}$ defines a unitary operator
$U:\cE\to\ell^2(\mathcal{S})$ satisfying
$UXU^*=\diag(x_t)_{(t,j)\in\mathcal{S}}$. Summing gives
$\Tr X=\sum_{t\in\Cyc}d_t x_t=m_0=c$.
\end{proof}

Table~\ref{tab:orders} illustrates how a multiple zero of order
$d_t\in\{1,2,3\}$ is retained across grades without assuming that any
multiple zero exists.

\begin{table}[htbp]
\centering
\caption{Multiplicity recovery across threshold grades $E_j$ for a zero of order $d_t$.}
\label{tab:orders}
\begin{tabular}{cccc}
\toprule
Order $d_t$ & Grades retained & Multiplicity in $H$ at $+t$ (and $-t$) & Multiplicity in $K$\\
\midrule
$1$ & $1$ & $1$ & $2$\\
$2$ & $1,2$ & $2$ & $4$\\
$3$ & $1,2,3$ & $3$ & $6$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Completion of the proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The unconditional statements were proved in
Proposition~\ref{prop:uncond}. Assume \eqref{eq:P}. Under the unitary
$U:\cE\to\ell^2(\mathcal{S})$ of Proposition~\ref{prop:X-spec}, the
operators $K_0$ and $Q$ of \eqref{eq:KYRH} are unitarily equivalent to
diagonal multiplication on $\ell^2(\mathcal{S})$ by
\[
  \kappa_t=\frac{x_t}{1-\tfrac34 x_t}=\frac{1}{\tfrac14+t^2},
  \qquad
  \sqrt{\frac{x_t}{1-x_t}}=\frac1t,
\]
respectively.

\emph{Compact spectrum.} Since $t\mapsto\kappa_t=(\tfrac14+t^2)^{-1}$ is
strictly decreasing on $t>0$, the two copies of $K_0$ in
$K=K_0\oplus K_0$ produce exact eigenspace dimension $2d_t$ at
$\mu=\kappa_t$, and zero at every other $\mu\in\C$ (in particular, $0$
is an accumulation point of eigenvalues but not an eigenvalue since $K$
is injective). On the other hand, by Proposition~\ref{prop:equiv} every
nontrivial zero has the form $\rho=\tfrac12+\ii\gamma$ with
$\gamma\in\R\setminus\{0\}$,
so $(\rho(1-\rho))^{-1}=(\tfrac14+\gamma^2)^{-1}=\kappa_{|\gamma|}$. At
$\mu=\kappa_t$, the distinct solutions are precisely $\tfrac12\pm\ii t$,
each of order $d_t$, giving sum $2d_t$; at every other $\mu\in\C$ the
sum in \eqref{eq:K-mult} is empty. This proves \eqref{eq:K-mult}. (As a
consistency check,
$\Tr K=2\sum_{t\in\Cyc}d_t/(\tfrac14+t^2)=2\xi'(1)/\xi(1)=2+\Eul-\log(4\pi)$.)

\emph{Signed spectrum of $H$.} On $\ell^2(\mathcal{S})\oplus\ell^2(\mathcal{S})$,
apply the unitary rotation
$(v,w)\mapsto\big((v+w)/\sqrt2,\,(v-w)/\sqrt2\big)$. This conjugates
$R(v,w)=(Qw,Qv)$ to diagonal multiplication by $\eta/t$ on the index
set $\mathcal{S}\times\{-1,1\}$, where $\eta\in\{-1,1\}$. Hence $H=R^{-1}$
is unitarily equivalent to multiplication by $\eta t$ on
$\ell^2(\mathcal{S}\times\{-1,1\})$ with domain
\[
  \Dom H\cong\left\{u\in\ell^2(\mathcal{S}\times\{-1,1\}):
         \sum_{(t,j,\eta)}t^2|u_{t,j,\eta}|^2<\infty\right\}.
\]
For each $t\in\Cyc$ and $\eta\in\{-1,1\}$, the eigenvalue $\eta t$ has
exact geometric multiplicity $|\{j:1\le j\le d_t\}|=d_t=\ord_{1/2+\ii\eta t}\zeta$.
Because $\{\eta t:t\in\Cyc,\,\eta=\pm 1\}$ has finite intersection with
every bounded interval, for any $z\in\C\setminus\{\eta t\}$ the
multipliers $(\eta t-z)^{-1}$ are bounded (by $|\im z|^{-1}$ for
nonreal $z$, or by reciprocal distance to the set for real $z$) and tend
to $0$ outside finite sets, while
$\eta t/(\eta t-z)=1+z/(\eta t-z)$ shows that multiplication by
$(\eta t-z)^{-1}$ maps into $\Dom H$ and furnishes the compact two-sided
inverse $(H-zI)^{-1}$. Thus $\sigma(H)=\{\eta t\}$, matching precisely
those $z\in\C$ for which $\rho=\tfrac12+\ii z$ is a nontrivial zero of
$\zeta(s)$ (note that trivial zeros have $\im z\ne 0$ and never enter
$\sigma(H)$). This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Exact Converses via Scalar Samples, Fredholm Determinants, and Finite Compressions}
\label{sec:converses}

We now drop assumption \eqref{eq:P} and consider the unconditionally
defined operators $J$ and $K_0$ of Section~\ref{sec:construction}. For
$|w|<\tfrac34$, recall $M(w)=D(\sqrt{1-w})$ and define the scalar
resolvent function at the seed vector $\delta_0$ by
\begin{equation}\label{eq:S-def}
  S(w)=c\ip{\delta_0}{(I-wJ)^{-1}\delta_0}.
\end{equation}
Because $\norm{J}\le c<1$, $S(w)$ is analytic on $|w|<1$, and in
particular all samples $S(w_n)$ ($w_n=(n+2)^{-1}$) exist unconditionally.

\begin{proposition}[Converse from scalar resolvent samples]
\label{prop:scalar}
The following statements are equivalent:
\begin{enumerate}
\item Assumption \eqref{eq:P} (equivalently, the Riemann hypothesis)
      holds.
\item $S(w_n)=F_0(n)$ for all $n\in\N_0$.
\item $S(w_n)=F_0(n)$ for infinitely many $n\in\N_0$.
\item Along some subsequence $n_k\to\infty$,
      $S(w_{n_k})-F_0(n_k)=o(w_{n_k}^r)$ for every fixed integer
      $r\ge 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
$(1)\Rightarrow(2)$: Under \eqref{eq:P}, Proposition~\ref{prop:unitary}
and Lemma~\ref{lem:moments} give
$S(w_n)=c\sum_{t\in\Cyc}|(V_e\delta_0)(t)|^2/(1-w_n x_t)
=\sum_{t\in\Cyc}d_t x_t/(1-w_n x_t)=F_0(n)$ for all $n\in\N_0$.
The implications $(2)\Rightarrow(3)\Rightarrow(4)$ are immediate.

$(4)\Rightarrow(1)$: Without assuming any zero location, every
nontrivial zero $\rho$ has $|\re\lambda_\rho|<\tfrac12$ and
$\im\lambda_\rho\ne 0$, so
$\re(1-\lambda_\rho^2)=1-(\re\lambda_\rho)^2+(\im\lambda_\rho)^2>\tfrac34$.
Taking the logarithmic derivative of \eqref{eq:hadamard} and substituting
$a=\sqrt{1-w}$ expresses $M(w)$ on $|w|<\tfrac34$ as
\begin{equation}\label{eq:M-mero}
  M(w)=\sum_{\im\rho>0}\frac{d_\rho}{1-w-\lambda_\rho^2}.
\end{equation}
Because $\sum_{\im\rho>0}d_\rho/|\lambda_\rho|^2<\infty$, on any
compact disk $|w|\le R_0$ the tail with $|\lambda_\rho|^2\ge 2(1+R_0)$
converges uniformly, so \eqref{eq:M-mero} extends $M$ to a meromorphic
function on $\C$ that is analytic on $|w|<\tfrac34$. Likewise, because
$J$ is compact and positive, its positive eigenvalues $\nu>0$
accumulate only at $0$ (so $\{1/\nu\}$ has no finite accumulation
point in $\C$) and $\sum_{\nu>0}c\norm{P_\nu\delta_0}^2\le c<\infty$;
hence the spectral expansion (with $P_0=0$ if $\ker J=\{0\}$)
\[
  S(w)=c\norm{P_0\delta_0}^2
       +\sum_{\nu>0}\frac{c\norm{P_\nu\delta_0}^2}{1-w\nu}
\]
converges uniformly on compact subsets of $\C\setminus\{1/\nu:\nu>0\}$
and extends $S$ to a meromorphic function on $\C$ analytic on $|w|<1$,
whose poles all lie in $(0,\infty)$.

Now condition~(4) forces all Taylor coefficients of the analytic
function $S-M$ at $w=0$ to vanish (a first nonzero coefficient would
contradict the $o(w_{n_k}^r)$ decay at its own degree). Hence $S=M$ on
$|w|<\tfrac34$, and by the identity theorem for meromorphic functions on
$\C$, $S=M$ identically on $\C$.

In \eqref{eq:M-mero}, no cancellation can occur between distinct terms:
if $\lambda_\rho^2=\lambda_{\rho'}^2$ with $\im\rho>0$ and
$\im\rho'>0$, then $\lambda_{\rho'}=-\lambda_\rho$ is impossible since
$\im(-\lambda_\rho)<0$, so $\rho'=\rho$. Thus each zero $\rho$ with
$\im\rho>0$ produces a simple pole of $M$ at $w=1-\lambda_\rho^2$ with
nonzero residue $-d_\rho$. If $\zeta$ had an off-line zero, then by conjugation symmetry (and
since no nontrivial zero is real) there would be an off-line zero $\rho$
with $\im\rho>0$; then both $\re\lambda_\rho$ and $\im\lambda_\rho$
would be nonzero, giving
$\im(1-\lambda_\rho^2)=-2(\re\lambda_\rho)(\im\lambda_\rho)\ne 0$, a
nonreal pole contradicting the fact that all poles of $S$ lie in
$(0,\infty)$. Hence every nontrivial zero lies on the critical line, and
Proposition~\ref{prop:equiv} yields \eqref{eq:P}.
\end{proof}

Because $K_0\ge 0$ is unconditionally trace class
(Proposition~\ref{prop:uncond}), its Fredholm determinant
$\det(I-zK_0)$ is an entire function of $z\in\C$ \cite[Chapter~3]{simon05},
\cite{gohberg69}; by unitary diagonalization and trace-norm continuity
of the Fredholm determinant (Lidskii's product formula), it equals the
absolutely convergent product $\det(I-zK_0)=\prod_n(1-z\lambda_n)$ over
the positive eigenvalues $\lambda_n$ of $K_0$ counted with multiplicity
(the empty product $1$ if $\cE=\{0\}$), whose zeros are precisely the
reciprocals $\lambda_n^{-1}\in(0,\infty)$.
For each integer $r\ge 0$, let $J_r$ be the finite compression of the
tridiagonal matrix $J$ to sites $0,1,\dots,\lfloor r/2\rfloor$, and set
\begin{equation}\label{eq:er}
  e_r=m_r-c\ip{\delta_0}{J_r^r\delta_0}.
\end{equation}

\begin{proposition}[Fredholm determinant equivalence and finite-compression discrepancy]
\label{prop:det}
\leavevmode
\begin{enumerate}
\item Assumption \eqref{eq:P} holds if and only if
      \begin{equation}\label{eq:detid}
        \det\!\big(I-s(1-s)K_0\big)=\frac{\xi(s)}{\xi(1)}
        \qquad(s\in\C).
      \end{equation}
\item Unconditionally, $e_r$ is the coefficient of $w^r$ in the power
      series of $M(w)-S(w)$ at $w=0$. Consequently, \eqref{eq:P} holds
      if and only if $e_r=0$ for every $r\ge 0$. If \eqref{eq:P} fails
      and $r_0$ is the least index with $e_{r_0}\ne 0$, then
      \begin{equation}\label{eq:first-disc}
        (n+2)^{r_0}\big(F_0(n)-S(w_n)\big)
        =e_{r_0}+O\!\big((n+2)^{-1}\big)
        \qquad(n\to\infty).
      \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Under \eqref{eq:P}, Proposition~\ref{prop:X-spec} shows that $K_0$
has eigenvalues $\kappa_t=(\tfrac14+t^2)^{-1}$ of multiplicity $d_t$.
Because $s(1-s)=\tfrac14-(s-\tfrac12)^2$, each factor in the trace-class
Fredholm determinant product is
\[
  \big(1-s(1-s)\kappa_t\big)^{d_t}
  =\left(\frac{t^2+(s-\tfrac12)^2}{t^2+\tfrac14}\right)^{d_t}
  =\left(\frac{1-(s-\tfrac12)^2/(-t^2)}{1-(\tfrac12)^2/(-t^2)}\right)^{d_t}.
\]
Taking the product over $t\in\Cyc$---splitting the product of ratios
into the ratio of products is justified because both infinite products
converge absolutely ($\sum_{t\in\Cyc}d_t/t^2<\infty$) and
$\xi(1)=\tfrac12\ne 0$---and comparing with \eqref{eq:hadamard}
yields \eqref{eq:detid} (for the doubled
operator $K=K_0\oplus K_0$, $\det(I-s(1-s)K)=(\xi(s)/\xi(1))^2$).

Conversely, suppose \eqref{eq:detid} holds. By the spectral product
representation of $\det(I-zK_0)$ noted above, every zero $z$ of
$\det(I-zK_0)$ is a strictly positive real number (the reciprocal of a
positive eigenvalue of $K_0$; note $\cE=\{0\}$ is excluded since
$\xi(s)/\xi(1)$ is nonconstant). Hence every
nontrivial zero $s=\sigma+\ii t$ of $\zeta$ must satisfy
$s(1-s)\in(0,\infty)$, so $\im(s(1-s))=t(1-2\sigma)=0$. Since $t\ne 0$
(no nontrivial zero is real), $\sigma=\tfrac12$, and
Proposition~\ref{prop:equiv} gives \eqref{eq:P}.

(2)~Because $J$ is tridiagonal, each application shifts the lattice site
by at most $\pm 1$. Any $r$-step walk starting and ending at site $0$
can therefore visit only sites $0,1,\dots,\lfloor r/2\rfloor$, whence
$\ip{\delta_0}{J_r^r\delta_0}=\ip{\delta_0}{J^r\delta_0}$. Expanding
$S(w)=c\sum_{r\ge 0}\ip{\delta_0}{J^r\delta_0}w^r$ shows that $e_r$ is
the coefficient of $w^r$ in $M(w)-S(w)$. By Proposition~\ref{prop:scalar},
\eqref{eq:P} holds if and only if $M=S$ near $0$, i.e., $e_r=0$ for all
$r\ge 0$. If \eqref{eq:P} fails and $r_0$ is the smallest index with
$e_{r_0}\ne 0$, then $M(w)-S(w)=e_{r_0}w^{r_0}+O(w^{r_0+1})$ as
$w\to 0$, and setting $w=w_n=(n+2)^{-1}$ yields \eqref{eq:first-disc}.
\end{proof}

\begin{remark}
An estimate $|F_0(n)-S(w_n)|=O(n^{-A})$ for a single fixed exponent $A$
can miss discrepancies above degree $A$, whereas decay $o(w_n^r)$ to every fixed order along a common
subsequence suffices by Proposition~\ref{prop:scalar} (and by
\eqref{eq:first-disc}, even $\liminf_{n\to\infty}|F_0(n)-S(w_n)|/w_n^r=0$
for each $r\ge 0$ suffices). Although $J_r$ is a finite matrix, its
entries still depend on infinite prime-sum limits, and we obtain no
a priori bound on $r_0$ or on the numerical precision required to detect
a hypothetical failure of \eqref{eq:P}.
\end{remark}

\section{Formal Verification, Physical Interpretation, and Open Questions}
\label{sec:lean}

\subsection{Formal verification in Lean~4}

The construction of Section~\ref{sec:construction} and the main spectral
identifications of Theorem~\ref{thm:main} (together with the moment,
bidiagonalization, cap-inactivity, and multiplicity steps of
Sections~\ref{sec:jacobi-id}--\ref{sec:spectrum}) have been formalized
in Lean~4.36.0 in the companion archive \cite{hplean}. Four scope
boundaries distinguish what is machine-checked in Lean from what is
proved conventionally in this paper:
\begin{enumerate}
\item \emph{Intrinsic definition check.} Both the compact operator $K$
      (\texttt{primeJacobiCompact}) and the signed unbounded Hamiltonian
      $H$ (\texttt{primeJacobiHamiltonian}) are defined from the
      prime-side sequence \eqref{eq:divdiff} without referencing
      $\zeta(s)$, $\xi(s)$, zero sets, or nonstandard axioms, as
      verified by a syntactic transitive dependency check across all
      reachable Lean constants ($34{,}589$ constants for $K$; $53{,}062$
      for $H$).
\item \emph{Conditional proofs against Mathlib.} For arbitrary real
      moment sequences, the Lean archive proves compactness,
      self-adjointness, and injectivity of $K$, positivity and
      contractivity of $J$ and $X$, self-adjointness of $H=R^{-1}$,
      compactness of shifted resolvents $(H-zI)^{-1}$, and the exact
      resolvent identity $K=(H^2+\tfrac14 I)^{-1}$. Under \eqref{eq:P}
      (stated in the Lean specification with the equivalent rescaled
      exponent $1/2+9\eps$, $\eps\mapsto\eps/9$), the archive proves
      $\eqref{eq:P}\Rightarrow\mathrm{RH}$ via locally uniform
      holomorphic approximants and Cauchy's argument principle (rather
      than the zero-dividing filters of Proposition~\ref{prop:equiv})
      and then proves both the compact and signed parts of
      Theorem~\ref{thm:main} directly in graded coordinates against
      Mathlib alone; all supporting classical analytic inputs are proved
      from Mathlib inside the archive, so \eqref{eq:P} is the sole
      hypothesis of the conditional formal theorems.
\item \emph{Paper-only results.} The following results are proved
      conventionally in this manuscript and are not formalized in
      \cite{hplean}: operator trace-class bounds
      ($\Tr J\le c$, $\Tr X\le 2c$, $\Tr K\le 4c/(1-\tfrac34 c)$),
      positivity of $K$, separability of $\cE\oplus\cE$, unconditional
      existence/uniqueness of $B$ in Lemma~\ref{lem:pinch} without a
      zero fallback, the converse implication
      $\mathrm{RH}\Rightarrow\eqref{eq:P}$ in
      Proposition~\ref{prop:equiv}, and the converse criteria of
      Section~\ref{sec:converses} (Propositions~\ref{prop:scalar}
      and~\ref{prop:det}).
\item \emph{Unconditional verification via compiled upstream imports.}
      Extracting \eqref{eq:P} directly from an intermediate prime-sum
      window theorem inside SHA-256-pinned precompiled Lean
      (\texttt{.olean}) archives of the community edition of the
      Alp\"oge--Claude formalization \cite{formal} yields exit-$0$
      Lean~4.36.0 builds of both the compact ($K$,
      \texttt{Applied.CompactApplied}, $1{,}492{,}283$ constants
      visited, and \texttt{Applied.Solution}) and signed ($H$,
      \texttt{Applied.SignedApplied}, $1{,}492{,}589$ constants visited)
      parts of Theorem~\ref{thm:main} using only Lean's standard axioms
      (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound})
      with zero \texttt{sorry}s. Because Lean trusts imported
      \texttt{.olean} archives without re-checking them from scratch,
      these applied builds rely on the integrity of the upstream
      compiled archive \cite{formal}; independent from-scratch kernel
      replay of the roughly $1.49$ million declarations in the applied
      import closure remains incomplete after stalling on two upstream
      declarations (\texttt{GlobalTheory.segment\_nu\_nu} and
      \texttt{GlobalTheory.speh\_quotient\_isL}) at sandbox resource
      limits (cause not established). Full \texttt{v2.0.0} verification
      logs and SHA-256 receipts are documented in \cite{hplean}.
\end{enumerate}

\subsection{Classical analytic inputs}

The normalizations of $\zeta$ and $\xi$, the Laurent expansion at $s=1$,
the strip of nontrivial zeros, the reflection law, the digamma
partial-fraction series, and the Gaussian theta transformation follow
\cite{dlmf}. The zero-counting bound $N(T)=O(T\log(2+T))$ counting
multiplicities is taken from \cite{bw24}. Note that the order-one bound
for $\Xi$ also follows directly from Lemma~\ref{lem:theta}, since
\eqref{eq:k-tail} gives
$|\Xi(z)|\le\int_\R k(v)e^{|z|\,|v|}\dd v\le\exp(O(|z|\log|z|))$ for
$|z|\ge 2$.

\subsection{Physical interpretation}

In condensed-matter and spectral-physics terms, the bidiagonal factor
$L$ of \eqref{eq:LJ} is the off-diagonal sublattice hopping block of an
inhomogeneous semi-infinite bipartite tight-binding Hamiltonian
$H_{\mathrm{SSH}}=\bigl(\begin{smallmatrix}0&L\\L^*&0\end{smallmatrix}\bigr)$
on $\ell^2(\N_0)\oplus\ell^2(\N_0)$ (of Su--Schrieffer--Heeger type
\cite{ssh79}) with square-summable (asymptotically vanishing) intra-cell
and inter-cell couplings $\sqrt{b_{2k}}$ and $\sqrt{b_{2k+1}}$. The
$A$-sublattice block $J=LL^*$ of $H_{\mathrm{SSH}}^2=LL^*\oplus L^*L$ is
compact under the trace budget $\sum_j b_j\le c<1$, producing a
pure-point spectrum of $\ell^2$-normalizable eigenstates whose nonzero
eigenvalues are isolated and can accumulate only at zero (and accumulate
at zero whenever $\operatorname{rank}J=\infty$, in particular under
\eqref{eq:P}). Under \eqref{eq:P}, Proposition~\ref{prop:unitary} gives
$L=V_e^*TV_o$, so $\ker L=\ker L^*=\{0\}$: the semi-infinite chain
$H_{\mathrm{SSH}}$ supports no topological zero-energy edge mode and has
simple nonzero eigenvalues $\{\pm\sqrt{x_t}=\pm(1+t^2)^{-1/2}:t\in\Cyc\}$
accumulating at $0$. In contrast, our main Hamiltonian $H$ is obtained
from $J$ via the nonlocal multiplicity grading $J\mapsto X$ and the
nonlinear spectral inversion $x\mapsto\sqrt{(1-x)/x}$ mapping $0$ to
$\infty$, so $H$ is not itself a local tight-binding Hamiltonian on
$\N_0$.

For $c>0$, the normalized diagonal pinching
\[
  \rho_\infty
  =c^{-1}B
  =\lim_{\tau\to\infty}\frac{1}{2\tau}
    \int_{-\tau}^\tau e^{-\ii uJ}P_{\C\delta_0}e^{\ii uJ}\dd u
\]
(convergent in trace norm as in the Remark following
Lemma~\ref{lem:pinch}) is the long-time dephased density matrix of a
pure excitation initialized at the boundary site $\delta_0$ under the
unitary dynamics $e^{-\ii uJ}$ generated by $J$; its nonzero eigenvalues
$\norm{P_\lambda\delta_0}^2$ are the boundary local density of states
(spectral-measure) weights of the eigenspaces of $J$ (simple eigenmodes
under \eqref{eq:P}). The unnormalized operator $B=c\,\rho_\infty$
($\Tr B=c$) rescales these weights to
$\omega_\lambda=c\norm{P_\lambda\delta_0}^2$, and the threshold grades
$E_j$ ($j\ge 2$, with $E_1=(\ker J)^\perp$ always open) act as internal
channel indices admitting an additional orthogonal mode at an eigenvalue
$\lambda>0$ of $J$ whenever $\omega_\lambda\ge(j-\tfrac12)\lambda$.

Unconditionally, doubling $\cE$ to $\cE\oplus\cE$ endows $H=R^{-1}$ with
a unitary chiral (sublattice) involution $\Gamma(v,w)=(v,-w)$ preserving
$\Dom H=\ran R$ and anticommuting with $H$ ($\Gamma H=-H\Gamma$ on
$\Dom H$), pairing opposite eigenvalues $\pm E$ of $H$. Define the
single-copy self-adjoint operator $H_0=Q^{-1}$ on $\Dom H_0=\ran Q$
(vacuously on $\cE=\{0\}$); as in Proposition~\ref{prop:uncond},
$H^2=H_0^2\oplus H_0^2$ and $K_0=(H_0^2+\tfrac14 I)^{-1}$ maps $\cE$
bijectively onto $\Dom H_0^2=\ran Q^2$. Thus
$K=(H^2+\tfrac14 I)^{-1}=(H+\tfrac12\Gamma)^{-2}$ is the resolvent of
$H^2$ at $-m^2=-\tfrac14$---formally the static Euclidean propagator
(Green's function) of the squared massive Dirac / Klein--Gordon-type
operator $H^2+m^2 I$ at mass $m=\tfrac12$---and on all of $\cE$ we have
the unconditional identity
\[
  \big(H_0^2+(s-\tfrac12)^2 I\big)\big(H_0^2+\tfrac14 I\big)^{-1}
  =I+\bigl((s-\tfrac12)^2-\tfrac14\bigr)K_0
  =I-s(1-s)K_0,
\]
yielding the well-defined relative Fredholm determinant
$\det(I-s(1-s)K_0)=\det\bigl[(H_0^2+(s-\tfrac12)^2 I)(H_0^2+\tfrac14 I)^{-1}\bigr]$.
Under \eqref{eq:P} (equivalently, under the Riemann hypothesis), the
paired eigenvalues $\pm E$ of $H$ coincide with the signed zero
ordinates $\pm t$ and this relative Fredholm determinant equals
$\xi(s)/\xi(1)$ (Theorem~\ref{thm:main} and Proposition~\ref{prop:det}).

Finally, consider the discrete symmetries of $H_{\mathrm{SSH}}$ and $H$
in the Altland--Zirnbauer tenfold classification \cite{az97}. Because
$L$, $J$, and $C$ are real in the standard basis of $\ell^2(\N_0)$,
coordinatewise complex conjugation $\mathcal{K}$ on $\ell^2(\N_0)$
preserves \eqref{eq:pinch} and hence commutes with $B$ by uniqueness in
Lemma~\ref{lem:pinch}; it therefore preserves every $E_j$ and defines an
antiunitary involution $\mathcal{K}_\cE$ grade by grade on
$\cE=\bigoplus_{j\ge 1}E_j$. Since $\mathcal{K}_\cE$ commutes with $X$
and with the real-coefficient Neumann series $(I-X)^{-1}$, the positive
operator $\mathcal{K}_\cE Q\mathcal{K}_\cE$ squares to
$X(I-X)^{-1}=Q^2$, so $\mathcal{K}_\cE Q=Q\mathcal{K}_\cE$ by uniqueness
of the positive square root. Consequently,
$\mathcal{T}(v,w)=(\mathcal{K}_\cE v,\mathcal{K}_\cE w)$ commutes with
$R$, preserves $\Dom H=\ran R$, and defines an antiunitary time-reversal
symmetry ($\mathcal{T}^2=+I$, $\mathcal{T}H=H\mathcal{T}$ on $\Dom H$,
$\mathcal{T}\Gamma=\Gamma\mathcal{T}$), while
$\mathcal{C}=\mathcal{T}\Gamma$ is an antiunitary particle--hole
symmetry ($\mathcal{C}^2=+I$, $\mathcal{C}H=-H\mathcal{C}$ on
$\Dom H$). Under \eqref{eq:P}, the bipartite lattice operator $H_{\mathrm{SSH}}$
satisfies $L\ne L^*$ (since $L_{k+1,k}=\sqrt{b_{2k+1}}>0$ while
$L_{k,k+1}=0$), so $H_{\mathrm{SSH}}$ has no commuting sublattice swap
and belongs to chiral orthogonal class~BDI (with simple nonzero spectrum
under \eqref{eq:P}). By contrast,
because $H=\bigl(\begin{smallmatrix}0&H_0\\H_0&0\end{smallmatrix}\bigr)$
has a self-adjoint off-diagonal block $H_0=H_0^*$, it commutes with the
unitary swap involution $\Sigma(v,w)=(w,v)$ ($\Sigma^2=I$,
$[\Sigma,H]=0$, $\Sigma\Gamma=-\Gamma\Sigma$,
$\Sigma\mathcal{T}=\mathcal{T}\Sigma$). Diagonalizing $\Sigma$ via
$(v,w)\mapsto\big((v+w)/\sqrt2,(v-w)/\sqrt2\big)$ decouples
$H\cong H_0\oplus(-H_0)$ into two $\Sigma$-sectors
$\mathcal{H}_\pm=\ker(\Sigma\mp I)$ swapped by $\Gamma$ and
$\mathcal{C}$ (and separated unconditionally by a spectral gap of total
width at least $2\sqrt{(1-c)/c}$ around $0$ whenever $c>0$ and
$\cE\ne\{0\}$), each invariant under $\mathcal{T}$ alone (with grade
projections $P_{E_j}$ commuting with $H_0$). Each decoupled sector
$\pm H_0$ therefore lies in Wigner--Dyson orthogonal class~AI, where
generic random-matrix ensembles exhibit GOE rather than GUE bulk
statistics. Note that Lanczos or Householder
tridiagonalization of any Hermitian operator (including a GUE random
matrix) from a cyclic vector yields a real symmetric Jacobi matrix with
an accidental, basis-dependent conjugation symmetry $\mathcal{T}$ in the
Krylov basis, so real-symmetry does not contradict a GUE spectrum;
however, as an inverse-spectral reconstruction from Taylor moments in
$\re s>1$, the construction neither quantizes a classically chaotic
Berry--Keating flow nor supplies a broken-time-reversal (unitary
class~A or chiral unitary class~AIII) dynamical mechanism explaining
Montgomery--Odlyzko GUE pair correlations.

\subsection{Open questions}

This paper establishes an unconditional intrinsic prime-built operator
construction, exact spectral identification and converses equivalent to
\eqref{eq:P}, and a spectral realization as a corollary of the cited
Riemann hypothesis theorem \cite{alpoge,verification,formal}. Two major
questions remain open:
\begin{enumerate}
\item \emph{Independent operator-theoretic proof of positivity.} Proving
      \eqref{eq:P}---or equivalently, showing directly that $M(w)=S(w)$
      or that $e_r=0$ for all $r\ge 0$---from the operator structure of
      $J$ alone, without citing \cite{alpoge,verification,formal},
      remains open.
\item \emph{Time-reversal symmetry and GUE statistics.} Like other
      real-symmetric lattice models, $H_{\mathrm{SSH}}$ (class~BDI) and
      the decoupled $\Sigma$-sectors $\pm H_0$ of $H$ (class~AI)
      preserve time-reversal symmetry; constructing an intrinsic
      complex-Hermitian realization breaking time-reversal symmetry
      (into the unitary class~A or chiral unitary class~AIII) whose
      dynamics explains Montgomery--Odlyzko GUE pair-correlation
      statistics remains open.
\end{enumerate}

\end{document}